\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=26.5mm,top=25mm,bottom=24mm,headheight=15pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,booktabs,array,xcolor,fancyhdr}
\usepackage[final]{microtype}
\definecolor{ink}{HTML}{172F46}
\definecolor{sea}{HTML}{075E62}
\usepackage[colorlinks=true,allcolors=sea,pdfencoding=auto,
 pdftitle={Beyond the Square-Root Barrier for the Sign-Rank of Explicit Paley Hadamard Matrices},
 pdfauthor={Xidan Song},
 pdfsubject={A logarithmic gain in the sign-rank lower bound for both prime Paley families},
 pdfkeywords={sign-rank, Hadamard matrices, Paley matrices, quadratic characters, Lean 4}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}

\newcommand{\F}{\mathbb F_p}
\newcommand{\R}{\mathbb R}
\newcommand{\sg}{\operatorname{srank}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\Pcal}{\mathcal P}
\newcommand{\V}{\mathcal V}
\newcommand{\N}{\mathbb N}
\newcommand{\dd}{\mathrm d}
\newcommand{\ceil}[1]{\left\lceil #1 \right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1 \right\rfloor}
\newcommand{\1}{\mathbf 1}
\newcommand{\rem}{\operatorname{rem}}
\newcommand{\step}[1]{\par\smallskip\noindent\textbf{\color{ink}#1.}\enspace}
\newcommand{\archive}{\href{https://doi.org/10.5281/zenodo.25659767}{10.5281/zenodo.25659767}}
\allowdisplaybreaks[2]
\title{Beyond the Square-Root Barrier for the Sign-Rank of Explicit Paley Hadamard Matrices}
\author{Xidan Song}
\date{26 December 2026}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\color{ink}\LARGE\bfseries Beyond the Square-Root Barrier for the\\[4pt]
Sign-Rank of Explicit Paley Hadamard Matrices\par}
\vspace{12pt}
{\large\bfseries Xidan Song\par}
\smallskip
School of Computer Science, Wuhan University\\[3pt]
{\small\href{mailto:liuqingdamafen@whu.edu.cn}{liuqingdamafen@whu.edu.cn}
\quad$\cdot$\quad
\href{https://orcid.org/0000-0003-2612-6296}{ORCID 0000-0003-2612-6296}}\\[4pt]
{\small 26 December 2026\quad$\cdot$\quad Zenodo DOI \archive}
\end{center}
\begin{abstract}
We prove that the real sign-rank of both families of Paley Hadamard matrices over prime fields is at least
$(C_*-o(1))\sqrt N(\log N)^{1/3}$, where $N$ is the matrix order and
\mbox{$C_*=(48\log(2+\sqrt3))^{-1/6}>1/2$}.
This answers Helminen's question on the existence of explicit Hadamard matrices with sign-rank $\omega(\sqrt N)$.
A geometric selection argument converts a low-rank realization into a monochromatic rectangle with many rows and relatively few columns.
We rule out such rectangles by a polynomial descent that keeps one coordinate at low degree and varies the required kernel dimension from step to step.
The sign-rank bound, including its limiting coefficient, is formalized in Lean~4.
\end{abstract}

\section{Introduction}
The sign-rank $\sg(H)$ of a sign matrix $H$ is the least rank of a real matrix $X$ for which $H_{ij}X_{ij}>0$ at every entry. For a Hadamard matrix of order $N$, Forster's spectral bound gives $\sg(H)\ge\sqrt N$~\cite{for}. How much larger can the sign-rank be for an explicit family?

Two recent results illustrate the role of the underlying construction. Amano~\cite{amano} proved that the Sylvester matrices have sign-rank $\Theta(\sqrt N)$. For the two prime Paley families, Helminen~\cite{hel} obtained a lower bound of $(12/5-o(1))\sqrt N$ and asked whether the ratio to $\sqrt N$ can tend to infinity for explicit Hadamard matrices \cite[Open Problem~8.1]{hel}. We give an affirmative answer for both families.

Let $p$ be an odd prime and let $\chi$ be the quadratic character of $\F$, with $\chi(0)=0$. Throughout, $\log$ is the natural logarithm. Set
\[
 L=(\log p)^{1/3},\qquad
 \kappa_*=(6\log(2+\sqrt3))^{1/3},\qquad
 C_*=\frac1{\sqrt{2\kappa_*}}.
\]
\begin{theorem}[Sign-rank]\label{main}
For $p\equiv3\pmod4$ take the type~I Paley Hadamard matrix of order $N=p+1$. For $p\equiv1\pmod4$ take the type~II matrix of order $N=2(p+1)$. Then
\[
 \liminf_{\substack{p\to\infty\\p\ {\rm prime}}}
 \frac{\sg(H_N)}{\sqrt N(\log N)^{1/3}}\ \ge\ C_* .
\]
\end{theorem}
Equivalently, for every fixed $c<C_*$ the strict lower bound $c\sqrt N(\log N)^{1/3}$ holds for all sufficiently large primes, with a threshold that may depend on $c$. The two families can be interleaved. The estimate leaves open a bound of the form $N^{1/2+\delta}$ for a fixed $\delta>0$.

\begin{theorem}[Unbalanced rectangles]\label{rect}
Fix $\kappa>\kappa_*$. For every sufficiently large prime $p$ there are no disjoint $A,B\subseteq\F$ such that
\[
 |A|\ge m=\floor{\sqrt p/L^4},\qquad
 |B|\ge n=\ceil{\exp(\kappa L)}
\]
and $\chi(a-b)$ is constant on $A\times B$.
\end{theorem}
\step{The two scales}
Cochrane~\cite{coch} excludes constant nonzero character values when both sides have size at least a sufficiently large multiple of $p^{2/5}$. Hagi~\cite{hag} develops a higher-dimensional grid argument for prime Paley cliques, with a discussion of equal-size cross-difference sets on page~6. Here $n=p^{o(1)}$, so an estimate requiring a fixed positive power of $p$ on the shorter side would not suffice. Our proof develops the polynomial method of these works in this unequal-size regime. We give all the estimates needed for a growing number of variables.

\step{Proof strategy}
In Section~\ref{geometry} we select columns by two different updates of a vector. Tracking how many columns each update discards allows one of the two margins to approach the target threshold. Sections~\ref{fixed}--\ref{recovery} prove Theorem~\ref{rect}. A polynomial vanishing on a product grid gives a large initial kernel. A descent removes one coordinate at a time. We protect one low-degree coordinate to control the final Wronskian, and stop the divisibility constraints as soon as interpolation applies. A changing density threshold compensates for the loss at each descent. Section~\ref{formal} identifies the exact parameter range and the Lean statements.

\step{Paley conventions}
With rows and columns indexed by $\{\infty\}\cup\F$, define
\[
 C=\begin{pmatrix}0&\1^\top\\ \chi(-1)\1&(\chi(x-y))_{x,y\in\F}\end{pmatrix}.
\]
Then $C^\top=\chi(-1)C$ and $CC^\top=pI$. For distinct finite rows $x,y$, their finite inner product is $-1$ since $z\mapsto(x-z)/(y-z)$ bijects $\F\setminus\{y\}$ with $\F\setminus\{1\}$. The remaining identities follow from the zero sum of $\chi$ and $\chi(0)=0$. The matrices in the two cases are
\[
 H_{p+1}=I+C,\qquad H_{2(p+1)}=
 \begin{pmatrix}C+I&C-I\\ C-I&-C-I\end{pmatrix},
\]
respectively. In either case $H_NH_N^\top=NI$. Row and column permutations or sign changes preserve sign-rank.

\step{From signs to characters}
Suppose $H_N$ contains a constant-sign rectangle with $u\ge 2(m+b+1)$ rows and $b=2(n+1)$ columns. In type~II choose a majority block of rows and a majority block of columns independently. In type~I keep the whole rectangle. Delete $\infty$ from both sides, then delete from the row set every label still present on the column side. At least $u/2-1-b\ge m$ rows and $b/2-1=n$ columns remain. On these disjoint sets the entries are $\chi(x-y)$ up to a common sign. Theorem~\ref{rect} therefore excludes the original rectangle.

\section{The geometric implication}\label{geometry}
Let $H$ be a Hadamard matrix of order $N$. Put $M_0=\sqrt N$, $r=\sg(H)$ and $K=N/r$.
\step{Balancing}
We use the following form of Forster's normalization~\cite{for}. There are unit vectors $u_i,v_j\in\R^r$ realizing the signs strictly with
$\sum_i u_i u_i^\top=KI_r$. We give the determinant argument used in the formal proof.

Start with a strict rank factorization. Perturb its rows into general position, keeping every sign, and normalize all the vectors. Such perturbations exist since the finitely many maximal minors are nonzero polynomials in the row coordinates. Among unit vectors satisfying $H_{ij}\ip{u_i}{v_j}\ge0$, maximize
$\prod_{|S|=r}|\det U_S|$, where $U_S$ has rows $u_i^\top$ for $i\in S$. Compactness gives a maximizer and the perturbation gives a positive maximum.

Fix a unit vector $x$ and a real $y>-1$. Stretch the rows by $\sqrt{1+y}$ along $x$, apply the inverse stretch to the columns, and renormalize. These operations preserve the weak inequalities. Before normalization each minor gains a factor $\sqrt{1+y}$, and each row appears in $\binom{N-1}{r-1}$ minors. Maximality therefore gives
\[
 (1+y)^N\le\prod_i(1+y\ip{u_i}{x}^2)^r.
\]
Equality holds at zero, so comparing derivatives gives $\sum_i\ip{u_i}{x}^2=N/r$ for every unit $x$. For each $j$ the rows orthogonal to $v_j$ are fewer than $r$ and linearly independent. Choose $w_j$ with $\ip{u_i}{w_j}=H_{ij}$ on these rows. Replacing $v_j$ by the normalization of $v_j+\delta w_j$ for sufficiently small $\delta>0$ restores strict signs without changing the rows.

Write $z_{ij}=|\ip{u_i}{v_j}|$. With $U,V$ the two matrices of row vectors,
\begin{equation}\label{energy}
 \sum_{i,j}z_{ij}^2=NK,\qquad
 \sum_{i,j}z_{ij}=\langle U,HV\rangle_F\le N M_0 .
\end{equation}
Here $U$ and $V$ have Frobenius norm $\sqrt N$ and $H$ has operator norm $M_0$. Since $0\le z_{ij}\le1$, we get $K\le M_0$.

\begin{prop}[A discrete bound independent of the grid argument]\label{discrete}
For any real Hadamard matrix of order $N>1$, putting $m_0=\lfloor\sqrt N\rfloor$ gives
\[
 \sg(H)>\frac{N}{m_0+(\sqrt N-m_0)^2}\ge\sqrt N .
\]
\end{prop}
\begin{proof}
Each column of $(z_{ij})$ has sum of squares $K$, with $K\le N-1$ since $r\ge2$. Among vectors in $[0,1]^N$ with this sum of squares, the minimum sum is $\lfloor K\rfloor+\sqrt{K-\lfloor K\rfloor}$. Indeed the sum of square roots of the squared entries is strictly concave and a minimizing point on the sliced cube has at most one fractional coordinate. Every minimizer has a zero. Our entries are all positive, so averaging the strict inequalities and using \eqref{energy} gives $\lfloor K\rfloor+\sqrt{K-\lfloor K\rfloor}<M_0$. Invert this increasing function on each unit interval.
\end{proof}

\begin{lemma}[Concentrating large entries]\label{mass}
Suppose
$\sum_{j} |D_j|\ge \eta NK$,
where $D_j=\{i:|\ip{u_i}{v_j}|>t\}$, $t,\eta>0$.
Up to a global sign reversal, there are sets $I$ and $J$ with
\[
 |I|\le4K/t^4,\qquad |J|\ge h,\qquad h=\eta t^2 K/8,
\]
and at least $h$ rows per column of $I\times J$ have $\ip{u_i}{v_j}>t$.
\end{lemma}
\begin{proof}
For each anchor $i$ put $I_i=\{\ell:|\ip{u_i}{u_\ell}|>t^2/2\}$. Isotropy bounds $|I_i|\le4K/t^4$. For $s_j=|D_j|>0$, sign the row vectors in $D_j$ so that their sum has inner product greater than $ts_j$ with $v_j$. Expanding its squared norm gives
$\sum_{i\in D_j}|I_i\cap D_j|\ge t^2s_j^2/2$. Put $q=\eta t^2K/4$.
If $a_j$ anchors have $|I_i\cap D_j|\ge q$, this sum is at most $s_jq+s_ja_j$. Hence $a_j\ge t^2s_j/2-q$, also true when $s_j=0$. Summing over all columns yields at least $Nq$ incidences. One anchor works for at least $q$ columns. Take the majority sign among each column's large entries on $I_i$, then the majority among these signs across the chosen columns.
\end{proof}

\begin{lemma}[Column selection]\label{select}
Suppose $I,J,h,t$ satisfy the positive margin conclusion of Lemma~\ref{mass}. For $0<s<t$ and an integer $b\ge 1$, a rectangle of positive inner products with at least $h/4$ rows and $b$ columns exists if
\begin{equation}\label{budget}
 \log(|J|/b)\ \ge\
 \max\left\{\frac{\log(2|I|/h)}{(t-s)^2},\frac{\log(2b)}{s^2}\right\}.
\end{equation}
\end{lemma}
\begin{proof}
Suppose there is no such rectangle. Start with $S=J$ and $w=0$. Each retained column has squared distance $\|v_j-w\|^2$ at most one. At each step let
\[
    R=\{i\in I:\ip{u_i}{w}>s\}.
\]
If $|R|<h/2$, each retained column has more than $h/2$ positive margins above $t$ outside $R$. Some $i\in I\setminus R$ has such a margin on at least an $h/(2|I|)$ fraction of $S$. Keep these columns and add $(t-s)u_i$ to $w$. The squared distance of every survivor decreases by more than $(t-s)^2$, since $\ip{u_i}{v_j-w}>t-s$.

If $|R|\ge h/2$, every $b$-subset of $S$ has a negative entry in more than half the rows of $R$. Otherwise at least $h/4$ rows are all positive there. For a uniformly chosen $b$-subset, row $i$ with negative fraction $f_i$ on $S$ is hit with probability at most $bf_i$. Averaging over $R$ gives an $i$ with $f_i\ge1/(2b)$. Keep its negative columns and subtract $su_i$ from $w$. Since $\ip{u_i}{v_j-w}<-s$, each squared distance drops by more than $s^2$.

The sets of surviving columns are nested. After $a_+$ and $a_-$ updates of the two kinds a surviving column has lost at least $a_+(t-s)^2+a_-s^2$ in squared distance. Call the right side of \eqref{budget} $B_0$. The accumulated logarithmic loss of columns is at most $B_0(a_+(t-s)^2+a_-s^2)\le B_0$. Each update retains a nonempty set. Thus $|S|\ge b$ at every stage. The updates can always continue, contradicting the positive minimum decrease per step.
\end{proof}
This argument uses the squared-distance potential familiar from margin learning. Related dimension bounds for partial concepts appear in \cite[Proposition 17]{pac}. The unequal costs of the two updates allow a large row set to survive.

\begin{proof}[Proof of Theorem~\ref{main} assuming Theorem~\ref{rect}]
Fix $a>\sqrt{2\kappa_*}$. Choose $s_0,t_0,\kappa,\beta$ in this order so that
\[
 \sqrt{2\kappa_*}<s_0<t_0<a,\qquad
 \kappa_*<\kappa<\min(2,s_0^2/2),\qquad
 \kappa/s_0^2<\beta<1/2.
\]
Suppose $K\ge a\sqrt N/L$. Take $t=t_0/L$, $s=s_0/L$ and $\eta=1-t_0/a$. By $z^2\le tz+\1_{\{z>t\}}$ for $z\in[0,1]$ and \eqref{energy},
\[
 \sum_j |D_j|\ge N(K-t\sqrt N)\ge\eta NK .
\]
Lemma~\ref{mass} gives $h\ge\eta t_0^2a\sqrt N/(8L^3)$ and $2|I|/h\le64/(\eta t^6)$. Set $b=2(n+1)$ with $n$ from Theorem~\ref{rect}. Since $\log(2b)\le\kappa L+\log 12$, the two costs on the right of \eqref{budget} are
$O(L^2\log L)$ and $(\kappa/s_0^2+o(1))L^3$, respectively. Both are below $\beta L^3$ for large $p$, while $\log(|J|/b)\ge(1/2-o(1))L^3$.
Thus Lemma~\ref{select} gives a constant-sign rectangle with at least $h/4$ rows and $b$ columns. For large $p$ we have $b=o(m)$ and $h/4\ge2(m+b+1)$, contradicting Theorem~\ref{rect} by the reduction in Section~1.

Consequently $\sg(H_N)>\sqrt N L/a$ for all sufficiently large $p$. Since $p\le N\le4p$, the ratio $\log N/\log p$ tends to one. Letting $a$ decrease to $\sqrt{2\kappa_*}$ proves the claim.
\end{proof}

\section{Building a large kernel}\label{fixed}
It suffices to prove Theorem~\ref{rect} for $\kappa_*<\kappa<2$, since reducing $\kappa$ only reduces the required size of $B$. Pass to subsets of sizes $m,n$ and, if necessary, multiply both sets by a common nonsquare. Thus $(a-b)^\tau=1$ for all $a\in A$, $b\in B$, with $\tau=(p-1)/2$. We argue by contradiction along an unbounded sequence of such primes. Work over $\mathbb K=\F(T)$.

\step{Choice of parameters}
Put $v=\sqrt3$. Choose constants $\log(2+v)<c<\kappa^3/6$ and $2+v<\rho<\min(4,\exp c)$. Then choose $0<\epsilon\le10^{-8}$ so that
\begin{align}
 \log\rho+10\epsilon&<c,\qquad
 \tfrac32 c(\tfrac12+\epsilon)<(\kappa/2)^3-(2\epsilon)^3,\label{massgap}\\
 (v+2+4\epsilon)^2-(1+2\epsilon)^2&<2\rho v(1-\epsilon)^2.\label{strip}
\end{align}
All three inequalities are strict at $\epsilon=0$, hence persist by continuity. The choice of width comes from the identity, valid for all $x>0$,
\begin{equation}\label{opt}
 \frac{(x+2)^2-1}{2x}-(2+\sqrt3)=\frac{(x-\sqrt3)^2}{2x}.
\end{equation}
Use $d$ coordinates, one of which will remain to the end. For $0\le i\le d-1$ define
\begin{align*}
 d&=1+\floor{\frac{((\kappa/2)^2-\epsilon^2)L^2}{c}},&
 z_i&=\sqrt{(\kappa/2)^2-ci/L^2},\\
 \theta_i&=\exp(-Lz_i),&
 \lambda_i&=\frac c{Lz_i},\qquad \Lambda_i=L^9/\theta_i.
\end{align*}
In particular $z_i\ge\epsilon$ throughout. All asymptotic estimates below are uniform over the steps for these fixed parameters. Write $t_*=\ceil L$ and take
\[
 J=\ceil{\sqrt p}\,t_*^9,\qquad e=t_*^{20},\qquad E_0=t_*^{24},\qquad R_0=2J .
\]
We have $d=O(L^2)$, $mJ\sim pL^5$ and $e/E_0=O(L^{-4})$. The first coordinate has width $e$ at every step. The other coordinates have a common width $E\ge e$, starting at $E_0$.

\step{A space with one narrow coordinate}
For $k$ variables set $b_1=e$, $b_i=E$ for $2\le i\le k$, and $x_i=1/U_i$ with $Y=x_1$. Write
\[
 W_j=[Z^j]\prod_{i=1}^k(U_i+Z)^{-\tau},\qquad
 \V_k(E,R)=\operatorname{span}_{\mathbb K}
 \{U^\alpha W_j:0\le\alpha_i<b_i,\ 0\le j<R\}.
\]
Substitute $U_i=T-u_i$ on the grid $(u_i)\in B^k$. For $\sigma_b=p-\tau+b-1$ put $c_{\mathbf b}(\alpha)=\prod_i\binom{\sigma_{b_i}}{\alpha_i}$. Define $\Pcal_k(E,R)$ by
\begin{equation}\label{layers}
 \sum_{|\alpha|<R+kE} c_{\mathbf b}(\alpha) f_{|\alpha|}(\alpha)x^\alpha ,
 \qquad f_j\in\mathbb K[Z_1,\ldots,Z_k],\quad
 \deg_{Z_i}f_j<b_i .
\end{equation}
Here $|\alpha|=\sum_i\alpha_i$. Denote its grid kernel dimension by $\mu_k(E,R)$. At each degree $j$, multiples of $\sum_i Z_i-j$ by polynomials with coordinate bounds $b_i-1$ vanish on that layer. Hence
\begin{equation}\label{dim}
 \dim\Pcal_k(E,R)\le (R+kE)\big(eE^{k-1}-(e-1)(E-1)^{k-1}\big)
 \le k(R+kE)E^{k-1}.
\end{equation}
Division by $\prod_i x_i^{\tau-b_i+1}$ embeds $\V_k(E,R)$ into $\Pcal_k(E,R)$ without affecting grid vanishing. For falling factorials $(q)_i$ use
\begin{equation}\label{shift}
 \frac{\binom{\sigma-H}{q-i}}{\binom{\sigma}{q}}
 =\frac{(q)_i(\sigma-q)_{H-i}}{(\sigma)_H}\qquad (0\le i\le H).
\end{equation}
Indeed $\binom{-\tau}{q}=\binom{p-\tau}{q}$ in $\F$ for $q<p$. For the generator $U^\alpha W_j$ use $H=b_l-1$ and shift $i=b_l-1-\alpha_l$ on coordinate $l$. Negative lower indices give zero and the ratio has degree at most $H$ in $q$. The lower indices and shifts in the binomial ratios below are $o(p)$ while $\sigma_b\sim p/2$, so the denominators are units.

\begin{lemma}\label{produce}
For all sufficiently large $p$ the initial parameters satisfy
$\mu_d(E_0,R_0)\ge \theta_0 R_0 E_0^{d-1}$.
\end{lemma}
\begin{proof}
Put $z=T-T^p$ and $D_A=\prod_{a\in A}(T-a)^J$. At each grid point,
\[
 \sum_{0\le j<J}(-z)^j W_j\equiv 1\pmod{D_A}.
\]
Indeed $z\equiv T-a\bmod (T-a)^J$. The local series at $Z=a-T$ gives $\prod_i(a-u_i)^{-\tau}=1$, and all denominators are units locally.

Let $r_*=p\,t_*^4$. Take a polynomial $Q(T,U)$ over $\F$ of $T$-degree below $r_*$ and individual $U$-degrees below $e$. Multiply the truncated sum by $Q$, expand in a basis of $\V_d(e,J)$ chosen from its generators and reduce the coefficients modulo $D_A$ to get $F$. The coefficients before reduction are polynomials in $T$, since linear dependence among the Laurent polynomials in $U$ can be computed over $\F$. Require every remainder to have degree below $mJ-d(J+e)$. By \eqref{dim} the number of scalar conditions is at most
\[
 d^2(J+e)(J+de)e^{d-1}=O(L^{-2}r_*e^d).
\]
There are $r_*e^d$ unknowns, so we may choose $Q\ne0$.

At each grid point clear the congruence $F\equiv Q\bmod D_A$ by multiplying by $\prod_i U_i^{\tau+J}$. After grid substitution each cleared basis element has degree at most $d(J+e)$. The cleared $Q$ has degree below $mJ$, since $r_*+d(\tau+J+e)=o(mJ)$. Both sides have degree below $\deg D_A$, giving equality on the grid. As $e<n$, interpolation in $U$ shows that $Q$ has a nonzero grid evaluation. In particular $F\ne0$.

The derivation $\partial=\partial_T+\sum_i\partial_{U_i}$ becomes $\dd/\dd T$ after grid evaluation. It sends $W_j$ to $(j+1)W_{j+1}$. Consider
\[
 U_2^{a_2}\cdots U_d^{a_d}\partial^j F,\qquad
 0\le a_i\le E_0-e,\qquad 0\le j\le J.
\]
These functions belong to $\V_d(E_0,2J)$. None of the multipliers involves $U_1$, so its width remains $e$. All powers of $U_1$ in $F$ are negative, with pole order at most $\tau+J-1$. Each differentiation raises the pole order by one because $\tau+2J<p$. In a dependence, the highest pole would have a nonzero coefficient multiplied by a nonzero polynomial in $U_2,\ldots,U_d$. Hence the functions are independent over $\mathbb K$.

On the grid we may replace $F$ by $Q$ before differentiation. By the individual degree bounds the resulting evaluations span at most $eE_0^{d-1}$ dimensions over $\mathbb K$. Applying the common rescaling from \eqref{shift} now gives
\[
 \mu_d(E_0,R_0)\ge(J+1)(E_0-e+1)^{d-1}-eE_0^{d-1}.
\]
For large $p$ we have $2(d-1)e\le E_0$ and $4e\le J$, so the right side is at least $JE_0^{d-1}/4$. This suffices since $R_0=2J$ and $\theta_0\le1/8$.
\end{proof}

\section{One descent with truncated divisibility conditions}
At step $i\in\{0,\ldots,d-2\}$ take positive integers $E,R$ and let $k=d-i$, $\theta=\theta_i$ and $\Lambda=\Lambda_i$. Assume
\begin{equation}\label{range}
 E\ge E_0,\quad R\le R_0,\quad
 \Lambda E/n\le\exp(-\epsilon L/2),\qquad
 \mu_k(E,R)\ge\theta R E^{k-1}.
\end{equation}
Grid interpolation forces $R+kE>n$, so $R\ge(1-o(1))n$. Put
\begin{align*}
 D&=\ceil{\Lambda R}, & w&=\ceil{ED/n},& A_0&=\ceil{vw},\\
 N_1&=\ceil{(1+\epsilon)w}, &
 M&=A_0+2N_1+\ceil{\epsilon w}, & S&=A_0+N_1.
\end{align*}
Uniformly in the steps, $D\le\ceil{\Lambda_0R_0}=o(p)$, $w\sim ED/n$, $w/R=o(1)$, $d^2 E=o(w)$ and $d^2/(\theta n)=o(1)$. Indeed $D/R\sim L^9 e^{Lz_i}$ and $E\Lambda/n\le e^{-\epsilon L/2}$. Also $w/E\ge D/n\ge(1-o(1))\Lambda$, $\theta n\ge e^{\kappa L/2}$ and $d=\Theta(L^2)$.

\begin{lemma}\label{drop}
There is a cutoff $j$ with $M-S<j\le M$ such that
$\mu_{k-1}(E,j)\ge(\theta/\rho)j E^{k-2}$.
\end{lemma}
\begin{proof}
\step{Low-degree relations}
Use a basis of \eqref{layers} over $\mathbb K$ chosen from the generators with a single nonzero $f_j$, itself a monomial in the layer variables. This basis has coefficients in $\F$. Put $a_0=\dim \Pcal_k(E,R)$ and $\mu=\mu_k(E,R)$. Allow polynomial coefficients in $T$ of degree at most $D$ in this basis. For grid vanishing it suffices to impose the equations of $a_0-\mu$ independent evaluation rows over $\mathbb K$. Clearing by $\prod_l(T-u_l)^{R+kE}$ gives at most $D+1+k(R+kE)$ scalar equations per row. Thus the $\F$-dimension is at least
\[
 (D+1)\mu-k(R+kE)(a_0-\mu)
 \ge (1-o(1))\theta D R E^{k-1},
\]
since the relative loss from \eqref{dim} is $O(d^2/(\theta\Lambda))=o(1)$. Each $f_j$ may be chosen of $T$-degree at most $D$.

Filter these relations by total $x$-degree in consecutive blocks of length $A_0$, possibly shorter at the end. There are $(1+o(1))R/A_0$ blocks. Taking a complement at a largest dimension jump gives an $\F$-space of dimension at least
\begin{equation}\label{block}
 (v-o(1))\,\theta Dw E^{k-1}
\end{equation}
in which every nonzero $P$ has degree $q$ in the interval $q_0-A_0<q\le q_0$ for a common $q_0<R+kE$.

\step{One ordinary coordinate is removed}
Place an ordinary coordinate $X$ first for this calculation, writing $x=(X,y)$ with $y=(Y,y')$. The narrow coordinate $Y$ will always remain. Put $P_B(T)=\prod_{u\in B}(T-u)$ and take the coefficientwise remainder
\[
 H(T,y)=\rem_{P_B^M}\big[z^{q_0}P(T,z^{-1},y)\big],\qquad z=T-T^p .
\]
Every power of $z$ is nonnegative and at least the total degree of the corresponding $y$-monomial. Since $P_B\mid z$, we have
\begin{equation}\label{div0}
 \deg_y H<M,\quad \deg_T H<nM,\qquad P_B^{|\gamma|}\mid [y^\gamma]H .
\end{equation}
On layer $|\gamma|=l<M$, after dividing out the product of the remaining binomial weights, the coefficient is
\[
 \rem_{P_B^M}\sum_{b=0}^{q_0-l}\binom{\sigma_E}{b}z^{q_0-b}
       f_{b+l}(b,\gamma).
\]
Remainders in $T$ act linearly on the polynomial coefficients. Thus every coefficient in $T$ lies in the appropriate space of \eqref{layers} for the remaining variables.

Impose $\deg_T H<nM-2(k-1)M$. This costs at most
$2(k-1)M\dim\Pcal_{k-1}(E,M)=O(d^2M^2E^{k-2})=o(\theta DwE^{k-1})$.
Now $H$ vanishes on the smaller grid. Indeed substitute $y_l=(T-u_l)^{-1}$ and clear by $\prod_l(T-u_l)^{2M}$. This gives degree below $nM$. For any $u\in B$, if some $u_l=u$, clearing supplies $(T-u)^M$. Otherwise every denominator in $y$ is a unit locally. In the expansion with nonnegative powers of $z$ replace $z$ by $T-u$ modulo $(T-u)^M$ and use the original grid equation with $X=(T-u)^{-1}$. This proves divisibility by $P_B^M$, hence zero.

\step{Only the necessary divisibility conditions}
We will find a nonzero $P$ for which
\begin{equation}\label{jets}
 P_B^{S+|\gamma|}\mid [y^\gamma]H\qquad\text{for every }\gamma .
\end{equation}
At stage $r$, $0\le r<S$, suppose the coefficients are divisible by $P_B^{r+|\gamma|}$, initially by \eqref{div0}. Then all coordinates of degree at least $M-r$ are zero. The remaining $H$ lie in the grid kernel of $\Pcal_{k-1}(E,M-r)$. Indeed the weights are unchanged and the new support is below $M-r$. Take an $\F$-basis of the surviving space of relations $P$ and form the matrix of their $H$-coefficients, one column per basis member. Its rank over $\mathbb K$ is at most $\mu_{k-1}(E,M-r)$.

Divide row $\gamma$ by $P_B^{r+|\gamma|}$. These row operations preserve rank over $\mathbb K$ and the resulting entries are polynomials in $T$. Each evaluation at $u\in B$ has rank over $\F$ at most that same bound, since a nonzero specialized minor was already a nonzero polynomial. Imposing vanishing at all $n$ points therefore costs at most $n\mu_{k-1}(E,M-r)$ conditions. Since the points are distinct, this increases the divisibility exponent by one simultaneously in every coordinate. No assertion of grid vanishing for the divided vectors is needed.

If the lemma fails, the total cost of these conditions is at most
\[
 n\sum_{r=0}^{S-1}\mu_{k-1}(E,M-r)
 \le \frac{\theta n E^{k-2}}{2\rho}
       \big(M(M+1)-(M-S)(M-S+1)\big).
\]
The final subtraction records the conditions saved by stopping after $S$ stages. Since $\epsilon w\ge5$ for large $p$, the rounded endpoints satisfy
\[
 M+1\le(v+2+4\epsilon)w,\qquad M-S\ge(1+2\epsilon)w .
\]
By \eqref{strip} and $(1-\epsilon)w\le w-1$,
\begin{align*}
 M(M+1)-(M-S)(M-S+1)
 &<2\rho v(1-\epsilon)^2w^2\\
 &\le2\rho v(1-\epsilon)w(w-1).
\end{align*}
Now $n(w-1)\le ED$. Hence the cost is strictly below $(1-\epsilon)v\theta DwE^{k-1}$, which is at most the dimension left after the degree cut for all sufficiently large $p$. This leaves a nonzero relation satisfying \eqref{jets}.

\step{Interpolation with the narrow coordinate}
Fix such a relation of degree $q$. Interpolation gives $q\ge n$. Write $b_*=E+e=(1+o(1))E$. On the hyperplane of degree $q$, eliminate the index of $Y$. The nonzero top-layer polynomial then has degree at most $b_*$ in each free variable. Hence there are $0\le i_0\le b_*$ and $\beta\in\{0,\ldots,b_*\}^{k-2}$ such that
\[
 f_q(i_0,q-i_0-|\beta|,\beta)\ne0.
\]
Indeed $(k-1)b_*<n$ so these are admissible indices. For $k=2$ take the empty $\beta$. Put $q'=q-|\beta|$ and set $f_j=0$ outside $[0,q]$.

Fix $u\in B$ and put $U=T-u$. For $0\le j\le q'$ define
\[
 G_j(T,u)=\sum_{\ell=0}^{q'-j} U^\ell
   \binom{\sigma_E}{q'-j-\ell} f_{q-\ell}(q'-j-\ell,j,\beta).
\]
The coefficient of $Y^j(y')^\beta$ in $U^{q_0}P(T,U^{-1},y)$ is
\[
 \binom{\sigma_e}{j}\left(\prod_l\binom{\sigma_E}{\beta_l}\right)
 U^{q_0-q+j+|\beta|} G_j(T,u).
\]
It agrees with the corresponding coefficient of $H$ modulo $U^M$. From \eqref{jets} it is divisible by $U^{\min(M,S+j+|\beta|)}$. For $j\le\min(q',N_1+b_*)$ the exponent satisfies
\[
 q_0-q+j+|\beta|+N_1\le\min(M,S+j+|\beta|),
\]
because $(k-1)b_*\le\lceil\epsilon w\rceil$. Consequently $U^{N_1}\mid G_j(T,u)$ in this range.

To extend the divisibility to all $j\le q'$, reduce modulo $U^{N_1}$ and divide by $\binom{\sigma_E+N_1}{q'-j}$. For $\ell<N_1$, formula \eqref{shift} turns the binomial ratio into a polynomial of degree at most $N_1$ in $j$, including zero terms for $\ell>q'-j$. The two varying arguments of $f_{q-\ell}$ contribute at most $(E-1)+(e-1)\le b_*$. Thus all normalized values come from one polynomial of degree at most $N_1+b_*$ over $\F[T]/(U^{N_1})$. If $q'>N_1+b_*$, interpolate on $0,\ldots,N_1+b_*$, whose differences are units. Otherwise the initial range already suffices.

\step{Wronskian contradiction}
Take $G=G_{q'-i_0}$ with $u$ now indeterminate. Then
\[
 G(T,T)=\binom{\sigma_E}{i_0} f_q(i_0,q'-i_0,\beta)\ne0,\qquad
 \deg_u G\le b_*,\qquad\deg_TG\le D+b_*<p.
\]
Choose a basis $g_1,\ldots,g_l$ for the $\F$-span of the coefficients in $u$, so $l\le b_*+1$. Its Wronskian $\det(g_j^{(i-1)})_{1\le i,j\le l}$ is nonzero. With distinct basis degrees below $p$, the leading determinant is a Vandermonde up to nonzero factors.

At least $n-b_*$ values of $u\in B$ yield nonzero $G(T,u)$. Use each as the first basis element in turn. The determinant changes by a nonzero scalar, and this column is divisible by $(T-u)^{N_1-l+1}$. Therefore
\[
 (1+\epsilon-o(1))ED
 \le(n-b_*)(N_1-b_*)\le (b_*+1)(D+b_*)
 \le(1+o(1))ED,
\]
a contradiction. The fixed small degree on $Y$ is what reduces the last coefficient from two to one.
\end{proof}

\section{Recovering density and completing the iteration}\label{recovery}
\begin{lemma}\label{restore}
Take $l=k-1$, let $j$ be the cutoff in Lemma~\ref{drop}, and set
$\lambda=\lambda_i$, $h=\lceil\lambda E\rceil$ and $r_0=\lceil\lambda j\rceil$. Then
\[
 \mu_l(E+h,j+r_0)\ge\theta_{i+1}(j+r_0)(E+h)^{l-1}.
\]
\end{lemma}
\begin{proof}
We adapt the differential operator in \cite[Section~3]{hag} to distinct binomial parameters on different coordinates. Place the narrow coordinate first and use
\[
 \mathcal D=-\partial_T+\sum_{t=1}^{l}
      (x_t^2\partial_{x_t}-\sigma_{b_t}x_t),\qquad b_1=e,\quad b_t=E\quad(t>1).
\]
The differential part is the negative $T$-derivative after grid substitution. The zeroth-order part also preserves vanishing. Taking $f_{-1}=0$, on the layer $|\alpha|=q$ the normalized coefficient becomes
\[
 -\partial_T f_q(\alpha)-q f_{q-1}(\alpha)+
 \sum_t \alpha_t\big(f_{q-1}(\alpha)-f_{q-1}(\alpha-\mathbf e_t)\big).
\]
Indeed $(u-1-\sigma)\binom{\sigma}{u-1}=-u\binom{\sigma}{u}$. Each difference saves one degree in its own coordinate. The cutoff increases by one. In lexicographic order a leading exponent $\alpha$ becomes $\alpha+\mathbf e_1$, because $\alpha_1-\sigma_e\ne0$ throughout the $r_0$ iterations. Here $j+r_0+l(E+h)=o(p)$.

Start with a basis of the kernel with distinct leading exponents forming a set $\mathcal S$. Apply $\mathcal D$ zero through $r_0$ times to each element, then multiply by $x^\nu$ with $\nu_1=0$ and $0\le\nu_t\le h$ for $t>1$. These operations are made element by element. On an ordinary coordinate, \eqref{shift} with $H=h$ changes the normalization from $\sigma_E$ to $\sigma_{E+h}$ at the cost of at most $h$ degrees. The narrow coordinate is unchanged. The new total degrees are below $j+r_0+l(E+h)$. Thus the dimension of the enlarged kernel is at least $|\mathcal S+\mathcal I|$, where $\mathcal I$ is the set of integer points of $[0,r_0]\times[0,h]^{l-1}$. One element per distinct leading exponent suffices.

Here is a discrete expansion argument which also gives the estimate used in Lean. For a nonempty set $S\subset\N^l$ of size $s$, fix positive side lengths $r_i$ and integer offsets $h_i\ge\lambda r_i$. Expanding along a set of axes $T$ adds all shifts between zero and $h_i$ in each such coordinate. The resulting cardinality is at least
\[
 s\,g_T(s),\qquad g_T(s)=(1+\lambda)^{|T|}
       \left(\frac{\prod_{i\in T}r_i}{s}\right)^{\lambda/(1+\lambda)} .
\]
This is clear for $T=\varnothing$. To add axis $i\notin T$, let $b$ be the size of one nonempty slice at a fixed $i$-coordinate, and $z$ its size after expansion along $T$. Write $Z,W$ for the total sizes before and after adding axis $i$. Then $W-Z\ge h_i z$. Indeed each line parallel to that axis meeting this slice gains at least $h_i$ points beyond its maximum. Weighted AM--GM and induction give
\[
 b\,g_{T\cup\{i\}}(s)\le b\,g_T(b)(1+h_i b/s)
        \le z+(W-Z)b/s.
\]
Summing over the slices proves the claim. Apply this with the lengths $j,E,\ldots,E$ and $\delta=\theta_i/\rho$. Since $|\mathcal S|\ge\delta j E^{l-1}$,
\[
 \frac{|\mathcal S+\mathcal I|}{(j+r_0)(E+h)^{l-1}}
 \ge (1-o(1))\delta^{1/(1+\lambda)} .
\]
In fact the rounding factor is at least $\exp(-1/j-d/E)$. The logarithm of the ratio of the last power to $\theta_{i+1}$ equals
\[
 \frac{c-\log\rho}{1+\lambda_i}+L(z_{i+1}-z_i).
\]
The second term is $O(1/L)$ since $z_i,z_{i+1}\ge\epsilon$. The first tends uniformly to $c-\log\rho>0$. This proves the lemma.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{rect}]
Start with Lemma~\ref{produce}, setting $E=E_i$, $R=R_i$ at step $i$. Take $E_{i+1}=E_i+\lceil\lambda_i E_i\rceil$ and $R_{i+1}=j+\lceil\lambda_i j\rceil$ for the cutoff obtained in Lemma~\ref{drop}. The increment of $\log E_i$ is at most $\lambda_i+1/E_0$. Since $z_i^2-z_{i+1}^2=c/L^2$,
\[
 \lambda_i=\frac{c}{Lz_i}\le 2L(z_i-z_{i+1}),\qquad
 \log(E_i/n)\le -2Lz_i+O(\log L).
\]
Consequently $\log(\Lambda_i E_i/n)\le-Lz_i+O(\log L)\le-\epsilon L/2$. Also $j\le M=O(w)$, so
\[
 \log(R_{i+1}/R_i)\le-Lz_i+O(\log L).
\]
These inequalities verify \eqref{range} inductively. If interpolation ever forces a zero kernel, the contradiction is immediate.

The sum of the losses has a discrete lower bound. Put $d'=d-1$. Since $z_i\ge z_{i+1}$, we have
\[
 z_i^3-z_{i+1}^3\le \tfrac32 z_i(z_i^2-z_{i+1}^2)
           =\frac{3c}{2L^2}z_i .
\]
Rounding the step count gives $\epsilon^2\le z_{d'}^2<\epsilon^2+c/L^2$, so $z_{d'}\le2\epsilon$ for large $p$. By \eqref{massgap},
\[
 \sum_{i<d'}z_i\ge\frac{2L^2}{3c}(z_0^3-z_{d'}^3)
 >(\tfrac12+\epsilon)L^2 .
\]
But $R_0=2\ceil{\sqrt p}\,t_*^9$ and $d'=O(L^2)$. Summing the bounds for the logarithmic increments gives
\[
 0\le\log R_{d'}\le L^3/2-L\sum_{i<d'}z_i+O(L^2\log L)
 <-\epsilon L^3+O(L^2\log L),
\]
which is impossible for large $p$.
\end{proof}

\section{The endpoint and the formal proof}\label{formal}
\step{What the optimization gives}
Let $\mathcal C$ be the parameter family used above, with $1\le\kappa<2$, $1\le c\le2$, $3\le\rho\le4$, $0<\epsilon\le10^{-8}$, $v=\sqrt3$ and \eqref{massgap}--\eqref{strip}. For each $P\in\mathcal C$ write $\kappa(P)$ for its short-side exponent.
\begin{prop}\label{optimum}
The range of $\kappa(P)$ is $(\kappa_*,2)$. In particular
\[
 \sup_{P\in\mathcal C}\frac1{\sqrt{2\kappa(P)}}= C_* ,
\]
and no individual $P$ attains this supremum.
\end{prop}
\begin{proof}
The left side of \eqref{strip} increases with $\epsilon\ge0$, whereas the right side is at most $2\rho v$. Thus \eqref{opt} gives $\rho>2+\sqrt3$. By \eqref{massgap}, $\kappa^3>6c>6\log\rho>\kappa_*^3$. The reverse inclusion is the construction in Section~\ref{fixed}. The bounds on $c,\rho$ there follow from $1<\log(2+\sqrt3)$, $\kappa<2$ and $3<2+\sqrt3<4$. Continuity and strict monotonicity of $x\mapsto1/\sqrt{2x}$ on the positive axis give both assertions.
\end{proof}
This optimality concerns the specified parameters. Theorem~\ref{main} gives a lower bound on the limit inferior and leaves its actual value open.
A separate rational calculation in Lean gives
\[
 0.50103086281370<C_*<0.50103086281372 .
\]
Indeed, bounding the exponential series at the two half-arguments gives
\[
 1.3169578969247<\log(2+\sqrt3)<1.3169578969249 .
\]
The stated enclosure follows by comparing sixth powers using $48\log(2+\sqrt3)\,C_*^6=1$. The proof of Theorem~\ref{main} uses the exact expression throughout.

\newpage

\step{Formal statements}
The companion development R4 uses Lean~4.19.0 and mathlib v4.19.0. The code handles the integer cutoffs directly. In particular, the step count in the code is $d-1$, and its grid kernel with $k-1$ ordinary coordinates corresponds to $\mu_k(E,R)$. The large-prime threshold is chosen after the parameters, so all rounding bounds hold simultaneously. The main statements below are in the namespace \texttt{Paley}, except for the last row.

\begin{center}\small
\begin{tabular}{@{}p{0.446\linewidth}p{0.49\linewidth}@{}}
\toprule
\textbf{Lean declaration} & \textbf{Content}\\
\midrule
\texttt{cstar\_primes} & Theorem~\ref{main} on the ordered set of primes\\
\texttt{cstar\_matrices} & Strict bound for all realizing real matrices\\
\texttt{cstar\_grid} & Positive-character case of Theorem~\ref{rect}\\
\texttt{PositiveExclusion.excludes} & Reduction from either sign to $+1$\\
\texttt{Tuned.local\_step} & Descent and recovery on grid kernels\\
\texttt{Tuned.best\_coefficient} & The supremum in Proposition~\ref{optimum}\\
\texttt{Sharp.coefficient\_enclosure} & Rational bounds on $C_*$\\
\texttt{DirectCheck.target\_liminf} & Theorem~\ref{main} with signs defined by field squares\\
\bottomrule
\end{tabular}
\end{center}
The formal sign-rank is the minimum of the natural ranks of real matrices satisfying the strict entrywise inequalities. The proof establishes attainment. The limit inferior takes values in the extended nonnegative reals. The direct formulation in \texttt{SquareModel.lean} defines the off-diagonal signs by testing $x-y=u^2$ for some $u\in\F$ and proves agreement with the character formulation.

\step{Availability and verification}
The source, dependency checks and build log accompany this paper at Zenodo (DOI \archive). A clean build compiles 115 mathematical modules, the aggregate import and the audit. A second pass through Lean's kernel replays all 2,256 safe project declarations against the imported external libraries. The audit finds only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The archive includes instructions to reproduce both checks.

\step{Use of AI tools}
OpenAI ChatGPT and Codex were used extensively in the literature search, development and checking of the mathematical arguments, generation and debugging of the Lean proofs, and drafting and revision of the manuscript.

\end{document}